\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\one}{\mathbf 1}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\diag}{\operatorname{diag}}
\title{Two count windows determine a hidden Markov generator}
\author{John Tripodo}
\date{December 24, 2026}
\begin{document}
\maketitle
\begin{abstract}
A finite continuous-time Markov chain is observed by a single Poisson reporter whose unknown intensity depends on its hidden state. We prove that for an irreducible chain with full-support initialization and distinct intensities, the joint distribution of the two total counts in any two adjacent, ordered windows determines the unknown number of states, all intensities, the initial distribution and every directed transition rate, up to relabeling. No photon times or controlled hidden states are required. The proof uses the atoms and one-sided density limits of the integrated intensity: after a no-transition atom fixes the starting state, the discontinuity at another state's intensity isolates a single directed jump. One window, even at every duration, can fail to determine entropy production; the ordering of two windows therefore has substantive value. We also give a dimension-dependent finite exact count-probability and factorial-moment cutoff and a matching short-window sample-complexity law of order $\varepsilon^{-2}t^{-2n}$ for additive accuracy $\varepsilon$, window length $t$ and $n$ states on compact positive separated models. At calibration collisions the inference can be singular even with full timestamps. These are identifiability and statistical theorems for the stated reporter model, not measurements of physical heat.
\end{abstract}

\section{Introduction}
Suppose an instrument has several invisible kinetic states. One records only a photon total in the morning and another in the afternoon, with the two windows adjoining. The question is not whether a fitted model can explain such data, but whether two genuinely different microscopic models can produce exactly the same distribution of the ordered pair of totals.

Complete timed observations of Markov-modulated Poisson processes (MMPPs) have a mature identification theory \cite{Ryden}. Fixed-interval counting is also a standard observation mechanism in parameter estimation \cite{Recursive}. We study a narrower, unusually compressed experiment: the \emph{single joint marginal of two totals}, with arbitrary fixed positive window lengths, unknown number of states and unknown distinct reporter rates. We allow one-way and absent microscopic transitions. In particular, order matters: observing the two windows separately as independent one-window experiments would not give the same information.

The key is most easily visualized before introducing any matrix inversion. The latent integrated intensity in a window of length $t$ equals $td_i$ on paths that never leave state $i$. These paths produce point masses. Paths that jump are spread continuously over intensity values. From a pair of windows, the point masses of the first window select the starting state of the second. The second-window density then has a jump at $td_j$ whose size is proportional to the rate $q_{ij}$. All paths with two or more transitions contribute continuously at that point. Thus a statistic that appears to discard all temporal detail still encodes every directed rate.

The first part is exact identification from a distribution, not from a single observed pair of integers. For estimation, the information loss can be severe: for $n\ge3$ hidden states and windows of lengths at most $t$, we obtain a sharp $t^{-2n}$ dependence in the number of independent fresh records needed for fixed small accuracy in stationary entropy production. Improving target accuracy by a factor two costs a factor of four in the order law; halving the maximum window duration costs a factor $2^{2n}$. We give the assumptions separately for exact reconstruction and for the statistical theorem, and explicitly identify the instability near indistinguishable reporter intensities.

\section{Observation model}
Write $Q=(q_{ij})_{i,j=1}^n$ for a row generator, $q_{ij}\ge0$ for $i\ne j$, $Q\one=0$. Let $X_s$ be the corresponding finite-state continuous-time Markov chain, started from a probability row $\alpha$. A noninvasive reporter has intensity $d_i\ge0$ while $X_s=i$. Conditional on the hidden path, it is an inhomogeneous Poisson counting process with independent increments on disjoint intervals. We do not observe the path, jump times of the hidden chain, or arrival times of the reporter. Let $N_1,N_2$ be the totals over $[0,t_1]$ and $[t_1,t_1+t_2]$, with known $t_1,t_2>0$. Both belong to the \emph{same} hidden trajectory. Put
\[
 A_b=\int_{I_b}d_{X_s}\,ds,\qquad
 \E[z_1^{N_1}z_2^{N_2}]=\E e^{(z_1-1)A_1+(z_2-1)A_2}.
\]
The two latent integrals are bounded. A complete count law determines all mixed factorial moments and hence all ordinary mixed moments of $(A_1,A_2)$:
\begin{equation}\label{eq:factorial}
 \E[(N_1)_p(N_2)_q]=\E[A_1^pA_2^q],
 \qquad (m)_p=m(m-1)\cdots(m-p+1).
\end{equation}
When comparing any two finite models their support rectangles fit in one compact rectangle. Polynomial approximation of continuous functions on this rectangle proves that equality of all moments implies equality of measures. Thus the exact count law fixes the latent integral law, without treating the integrals as observed data.

For clarity, a concrete realization of this model uses Poisson uniformization. Choose
\[
 \Lambda=1+\sum_i |q_{ii}|,\qquad P=I+Q/\Lambda.
\]
The matrix $P$ is stochastic. In a window of length $t$, a rate-$\Lambda$ Poisson process generates virtual transition times; at each such time use $P$, allowing self-transitions. For a word of $k$ virtual steps, the free holding times $u_1,\dots,u_k$ have $u_r>0$ and $\sum_r u_r<t$, the final holding time being $t-\sum_r u_r$. The joint word-and-holding-time density on this simplex is $e^{-\Lambda t}\Lambda^k$ times the word's product of $P$-entries. This standard finite-state realization (including $k=0$) gives the integrated intensity and the terminal state literally. The two windows are glued by the terminal/start state; conditional reporter totals are independent Poisson variables given the latent integrals. The Lean proof below uses precisely this realization, rather than postulating properties of the latent density.

For irreducible $Q$, let $\pi$ be its unique stationary row. We use the conventional stationary path entropy-production rate \cite{Schnakenberg}, in nats per unit time,
\[
 \sigma(Q)=\sum_{i<j}(\pi_iq_{ij}-\pi_jq_{ji})
                  \log\frac{\pi_iq_{ij}}{\pi_jq_{ji}}.
\]
A pair with both flows zero contributes zero; a pair with exactly one flow zero contributes $+\infty$. This is not a bath-heat identity without further physical assumptions.

\section{Exact reconstruction}
\begin{theorem}[Two ordered windows]\label{thm:exact}
Let the unknown finite row generator $Q$ be irreducible, the unknown initial law $\alpha$ have full support, and the unknown nonnegative intensities $d_i$ be pairwise distinct. For every fixed $t_1,t_2>0$, the joint count law uniquely determines $n,d,\alpha,Q$, up to a common permutation of the states. In particular it determines stationary entropy production, including one-way infinities.
\end{theorem}
This statement includes nonstationary starts and zero individual rates. It needs neither a genericity hypothesis on $Q$ nor distinct eigenvalues of $Q$.

\subsection{No-jump atoms select a state}
For a bin of length $t$, the only atoms of the latent scalar integral occur at $td_i$, with mass $\alpha_i e^{tq_{ii}}$. A path with $k\ge1$ actual jumps and a prescribed sequence of states has a continuous density in its $k$ holding-time coordinates on a simplex. Its integrated intensity is a nonconstant affine function of these coordinates: consecutive visited states have different intensities. A fixed level set is a null hyperplane. Summing over the countably many state sequences proves the assertion; finite rates ensure nonexplosion. In particular, returning to the same hidden state is not the same event as having no jumps.

Both bins have full-support starting laws: remaining in any originally occupied state has strictly positive probability. Thus the first marginal atom set identifies $n$ and $d$; label states by increasing $d_i$. The joint atoms at $(t_1d_i,t_2d_i)$ have masses $m_{12,i}=\alpha_i e^{(t_1+t_2)q_{ii}}$, whereas the first marginal masses are $m_{1,i}=\alpha_i e^{t_1q_{ii}}$. Hence
\begin{equation}\label{eq:diag}
 q_{ii}=t_2^{-1}\log(m_{12,i}/m_{1,i}),
 \qquad \alpha_i=m_{1,i}e^{-t_1q_{ii}}.
\end{equation}
Restrict the latent pair measure to the line $A_1=t_1d_i$ and normalize by $m_{1,i}$. By the Markov property its second coordinate is exactly the integrated intensity in a length-$t_2$ bin started at $i$. This operation is performed on a mathematically identified measure; it is not conditioning experimental data on an unobserved event.

\subsection{Density jumps select an edge}
\begin{lemma}[Directed-rate formula]\label{lem:jump}
For a length-$t$ trajectory started in state $i$, let $W=\int_0^t d_{X_s}\,ds$. If the real $d_i$ are distinct, then for every $j\ne i$,
\begin{equation}\label{eq:jump}
 q_{ij}=(d_j-d_i)e^{-tq_{jj}}
 \lim_{h\downarrow0}
 \frac{\Prb(td_j-h<W<td_j)-\Prb(td_j<W<td_j+h)}{h}.
\end{equation}
\end{lemma}
\begin{proof}
There is a no-jump atom only at $td_i$. A one-jump path from $i$ to $a\ne i$, at time $s$, has weight $q_{ia}e^{sq_{ii}+(t-s)q_{aa}}ds$ and integral $td_a+(d_i-d_a)s$. Thus its density on the open interval joining $td_i$ and $td_a$ is
\[
 \frac{q_{ia}e^{sq_{ii}+(t-s)q_{aa}}}{|d_i-d_a|},
 \qquad s=\frac{x-td_a}{d_i-d_a}.
\]
Only $a=j$ gives a discontinuity at $td_j$, and its left-minus-right limit is $q_{ij}e^{tq_{jj}}/(d_j-d_i)$.

To see that all other paths with at least two jumps add no discontinuity there, fix a sequence $s_0=i,s_1,\ldots,s_k$, $k\ge2$, of successive distinct states. Its holding times $h_0,\ldots,h_k$ are nonnegative and sum to $t$; the unnormalized path density, in any chart eliminating one holding time, is
\[
 w(h)=\prod_{\ell<k}q_{s_\ell s_{\ell+1}}
         \exp\left(\sum_{\ell=0}^k q_{s_\ell s_\ell}h_\ell\right).
\]
Fix $u=(h_2,\ldots,h_k)$ and integrate out $h_0$ with $h_1=t-\sum u-h_0$. The integrated intensity is affine in $h_0$ with slope $d_i-d_{s_1}\ne0$. The density at $x$ is the integral of $w/|d_i-d_{s_1}|$ evaluated at the inverse affine coordinate, with zero contribution outside the interval between the two endpoint values
\[
 L_a(u)=td_a+\sum_{\ell=2}^k(d_{s_\ell}-d_a)h_\ell,
 \qquad a=i,s_1.
\]
Neither endpoint function is identically $td_j$: for $a=i$ the constant differs, and for $a=s_1=j$ the coefficient with $s_2\ne s_1$ differs. Hence the exceptional $u$ lie in null hyperplanes. For almost every $u$ the integrand is continuous at $x=td_j$. It is bounded by $M^k/\delta$, where $M=\max_{a\ne b}q_{ab}$ and $\delta=\min_{a\ne b}|d_a-d_b|>0$. Dominated convergence proves continuity for this sequence. Its density is bounded in absolute value by
\[
 \frac{M^k t^{k-1}}{\delta(k-1)!}.
\]
There are at most $n^k$ sequences. The exponential-series majorant is summable, so the sum over all $k\ge2$ is uniformly convergent and continuous at $td_j$. The two interval-average limits in \eqref{eq:jump} therefore differ only by the one-jump endpoint. This proves the formula, including when $q_{ij}=0$.
\end{proof}
Applying Lemma~\ref{lem:jump} to the conditional integral laws and using \eqref{eq:diag} gives all entries of $Q$, and proves Theorem~\ref{thm:exact}. The argument uses only real probability measures, affine coordinates on holding-time simplices and an exponential majorant. In particular it is not an eigenvalue-identification algorithm.

\paragraph{Worked example.}
Consider intensities $d_1=1,d_2=4$, rates $q_{12}=2,q_{21}=3$, and window lengths both one. The first atom at $1$ selects state 1; the second conditional integral has an atom $e^{-2}$ at 1. The continuous density just below 4 exceeds the density just above it by $2e^{-3}/3$. Multiplying this difference by $(4-1)e^{3}$ recovers $q_{12}=2$. Starting from the atom at 4 instead, the signed density difference at 1 is $-3e^{-2}/3$; multiplying by $(1-4)e^2$ recovers $q_{21}=3$. No individual observed photon count needs to equal its latent integrated intensity.

\begin{theorem}[An unknown switch]\label{thm:switch}
Allow the generator and distinct intensity list to be $(Q_1,d^{(1)})$ in the first bin and $(Q_2,d^{(2)})$ in the second. Both generators are unknown and irreducible, both lists unknown, the initial law has full support, and the hidden state passes unchanged through the known boundary. The ordered count law identifies both lists and their alignment, and $Q_2$. If the first bin starts stationary for $Q_1$, it also identifies $Q_1$.
\end{theorem}
\begin{proof}
Marginal atom locations identify both lists and joint atom locations match them. Their joint masses are $\alpha_i e^{t_1q_{1,ii}+t_2q_{2,ii}}$. The joint-to-first marginal ratios recover the second diagonal, and Lemma~\ref{lem:jump} recovers the full $Q_2$. If the first bin starts stationary, the joint-to-second marginal ratios recover the first diagonal and hence $\alpha$ from the first atoms. Restriction to a second-bin atom conditions the first-bin past on its endpoint state. By stationary time reversal this past, read backward, has generator $Q_1^*=\diag(\alpha)^{-1}Q_1^T\diag(\alpha)$ and known initial state; its scalar integrated intensity is unchanged by time reversal. The lemma recovers $Q_1^*$ and therefore $Q_1$. No assertion of first-generator identification in the nonstationary switched case is needed.
\end{proof}

\section{Why two windows, and why distinct intensities?}
\subsection{A single-window counterexample}
An unordered stationary single-window integral is invariant under stationary time reversal. More strongly, the following construction shows that it need not even determine the magnitude of stationary dissipation. Fix $n\ge4$ distinct positive calibrated intensities, and $D=\diag(d)$. Let $a,b$ be orthonormal degree-two and degree-three discrete orthogonal polynomials on these intensities in the ordinary Euclidean inner product. They are perpendicular to $\one$ and $d$, and $c=b^TDa\ne0$ by the leading degree of $Da$. Put
\[
 R=I-\one\one^T/n,\quad Q=C(\one\one^T-nI)+RDR+aa^T,\quad P=-ab^T/c.
\]
For sufficiently large $C$, $Q$ and $Q'=Q-[D,P]$ are positive row generators with uniform stationary law; $Q$ is symmetric and $Q'$ is not. Here $[D,P]=DP-PD$. To verify observational equality, write $K=Q-D$. Direct multiplication gives $P^2=0$, $[K,P]=P$, $PKP=0$, $PDP=-P$, $P\one=\one^TP=0$. For $u\ne1$, the invertible $S(u)=I+P/(u-1)$ satisfies
\[
 S(u)^{-1}(Q-uD)S(u)=Q'-uD .
\]
Both endpoint vectors are fixed. Consequently $n^{-1}\one^T e^{t(Q-uD)}\one$ agrees with the corresponding expression for $Q'$ at every $t>0,u\ne1$ and by continuity at $u=1$. This is the Laplace transform of the latent integral and gives identical single-window total-count laws for \emph{all} durations. To see nonsymmetry of $Q'$, symmetry of $[D,P]$ would imply $(d_i-d_j)(P_{ij}+P_{ji})=0$; hence $P+P^T$ diagonal. Its product with $\one$ vanishes, so $P$ would be skew-symmetric, impossible for a nonzero real rank-one matrix. Thus $\sigma(Q)=0<\sigma(Q')$. This obstruction is about exact magnitude, not merely direction of current.

\subsection{A repeated intensity can conceal dissipation even with timestamps}
Let $d=(1,1,2)$ and take
\[
 Q=\begin{pmatrix}-3&1&2\\1&-4&3\\2&3&-5\end{pmatrix},\qquad
 Q'=\frac1{80}\begin{pmatrix}-239&89&150\\71&-321&250\\168&232&-400\end{pmatrix}.
\]
These positive generators have uniform stationary distribution. The first is symmetric, the second is not. With
$S=\left(\begin{smallmatrix}9/10&1/10&0\\1/10&9/10&0\\0&0&1\end{smallmatrix}\right)$,
we have $Q'=S^{-1}QS$, and $S$ commutes with $D$ and fixes the endpoint probability and ones vectors. The same similarity then cancels across products of tilted semigroups for every ordered list of count intervals, not merely a single total. Thus the full timestamped reporter process agrees while entropy production differs. These three-state realizations cannot be reduced to two stationary hidden states: the two-point intensity correlation $R(t)=\pi D e^{tQ}D\one$ is identified by full timed factorial moments. Its derivative Hankel matrix through order four is the Gram matrix of $d,Qd,Q^2d$ divided by three; these columns have determinant $-44$ (up to the orientation of the columns). For an $m$-state model such a Hankel matrix has rank at most $m$. The rank-three witness excludes $m<3$.

Now change the second intensity in both models to $1+\delta$ for $0<\delta<1$. Exact identification becomes possible, but it is poorly conditioned. For either generator, compare its perturbed photon experiment to its own unperturbed one by augmenting with the hidden path. Conditional Poisson relative entropy over exposure $T$ is at most $\delta^2 T$, from $\log x\le x-1$ and original intensity at least one. Marginalization and Pinsker, together with equality of the unperturbed observed laws, give
\begin{equation}\label{eq:collision}
 \TV(P_Q^\delta,P_{Q'}^\delta)\le \sqrt{2}\,\delta\sqrt T.
\end{equation}
The two microscopic entropy productions have not changed. A test separating them with a fixed power-minus-size gap $a>0$ therefore needs $T\ge a^2/(2\delta^2)$ even with full timestamps. This argument also applies to independent fresh records of total exposure $T$. It gives no matching upper at a calibration collision.

\section{A finite exact-data consequence}
If the unknown number of states is at most a known $N$, there is a conservative polynomial cutoff on the amount of \emph{exact} distributional data needed. In the two-window model of Theorem~\ref{thm:exact}, either all joint count probabilities or all mixed factorial moments of total order at most
\[
 M_2(N)=2N^2-1+4N^2(4N^2-1)(N-1)
\]
suffice to reconstruct the generator. For $N=3$ this bound is $2537$; it is not an optimal moment count or a proposed estimator. Appendix~\ref{app:finite-comparison} proves the cutoff, including the unknown-switch extension. Without a bound on state count, no fixed finite list of factorial moments suffices for universal entropy-production identification. For statistical estimation we can use much lower orders, as the next section shows.
\section{The price of short windows}\label{sec:sample}
Identification does not guarantee efficient estimation. We now fix the state count $n\ge3$, impose $a\le q_{ij}\le b$ for $i\ne j$ with $0<a<b<\infty$, and use stationary starts. We either know the distinct positive intensities $d_1<\cdots<d_n$, or assume that they lie in a fixed nonempty compact class with $0<m\le d_i\le M<\infty$, $d_{i+1}-d_i\ge g>0$ (for known calibration take $m=\min_i d_i$ and $M=\max_i d_i$). Each run is an independent fresh stationary trajectory observed in two adjacent ordered bins. All constants below may depend on $n$, the rate bounds, the fixed calibration or its compact bounds and the specified confidence, but not on the small duration or accuracy.

\begin{theorem}[Joint duration and accuracy law]\label{thm:rate}
Fix failure probability $\beta\in(0,1/2)$. The minimax number of independent runs that guarantees additive error at most $\varepsilon$ in stationary entropy production, with both bin lengths at most $t$, is
\[
 \boxed{\ \Theta_{\beta}(\varepsilon^{-2}t^{-2n})\ }
\]
uniformly for all $0<t<t_0$ and $0<\varepsilon<\varepsilon_0$, for suitable positive constants $t_0,\varepsilon_0$. The upper bound also estimates the directed generator and stationary masses (and unknown separated calibration) in a fixed norm; one fixed duration ratio $(t,\lambda t)$ suffices. The lower bound holds even for adaptive choice of the two durations using earlier independent count pairs. The number of states is known for this statistical theorem. In particular, with a deterministic total exposure cap the optimal exposure has order $\varepsilon^{-2}t^{-(2n-1)}$.
\end{theorem}

\subsection{First-jump tomography: cancel the no-jump background}
Let $F_{ij}=\pi_iq_{ij}$ for $i\ne j$ and let $X,Y$ denote normalized integrals in the bins $t,\lambda t$. For any polynomial $f(x,y)$ vanishing on the diagonal, the zero-jump term is exactly zero. The one-jump paths and the probability $O(t^2)$ of multiple jumps give, uniformly on the parameter class,
\begin{equation}\label{eq:leading}
 t^{-1}\E f(X,Y)=A_d(F;f)+\lambda B_d(F;f)+O(t),
\end{equation}
where
\begin{align*}
 A_d(F;f)&=\sum_{i\ne j}F_{ij}\int_0^1 f((1-u)d_i+ud_j,d_j)\,du,\\
 B_d(F;f)&=\sum_{i\ne j}F_{ij}\int_0^1 f(d_i,(1-u)d_i+ud_j)\,du.
\end{align*}
Indeed a jump in the first bin joins two intensities in the first coordinate of $(X,Y)$ while the second coordinate equals the destination intensity; the reverse arrangement holds for a second-bin jump. On each of these single-jump paths the exponential survival factors are $1+O(t)$.

For destination $j$, use the cardinal polynomial $L_j(y)=\prod_{i\ne j}(y-d_i)/(d_j-d_i)$ and $f_{jk}=(x-y)x^kL_j(y)$ for $0\le k\le n-2$. The $A_d$ measurements decouple by destination. For each $j$, the linear map from the $n-1$ incoming flows to $n-1$ latent density heights on the adjacent intervals $(d_l,d_{l+1})$ is invertible by successive differences: the heights are cumulative incoming $F_{ij}/|d_i-d_j|$ separately on the two sides. The moment matrix converting these heights to $A_d(F;f_{jk})$ has entries
\[
 M_{kl}=\int_{d_l}^{d_{l+1}}(x-d_j)x^k\,dx .
\]
Its determinant, after multiplying columns by their constant signs, is the integral over the product of adjacent intervals of $\prod_l|x_l-d_j|$ times the Vandermonde $\prod_{r<s}(x_s-x_r)$. This is strictly positive. Hence the square map $A_d$ is invertible on the directed flows. Choose a fixed $0<\lambda\le1$ so that $\lambda\|A_d^{-1}B_d\|<1/2$; then $A_d+\lambda B_d$ is invertible. In the unknown-calibration case one uniform $\lambda$ is possible by compactness and the separation bound. All $f_{jk}$ lie in the span of the fixed polynomials $(x-y)x^ky^l$ with $k+l\le2n-3$. Therefore the leading map $C(d)$ using these calibration-independent polynomials has a uniformly positive smallest singular value on flow space, and is uniformly Lipschitz in $d$. This proves the required leading separation without estimating hidden jumps.

\subsection{Exact moment fitting removes the small-time bias}
The leading formula alone would leave an $O(t)$ bias; to handle arbitrarily small $\varepsilon$ relative to $t$ we fit the \emph{exact} moment vector. Parameterize by $\vartheta=(\pi,F,d)$ (omit $d$ when known). The constraints
\[
 \sum_i\pi_i=1,\quad \operatorname{div}F=0,\quad
 a\pi_i\le F_{ij}\le b\pi_i,\quad
 \pi_i\ge a/(a+(n-1)b)
\]
define a compact convex feasible set in the flow and probability variables. The last bound follows from stationarity and the rate bounds. For unknown $d$ we may enlarge the calibration class to the convex compact box with the stated gaps.

Let $\Phi_t(\vartheta)$ consist of first-bin moments through degree $2n-1$ (degree $n-1$ when calibrated), and $t^{-1}\E[(X-Y)X^kY^l]$ for $k+l\le2n-3$. The exact normalized joint moment-generating function is
\[
 \pi\exp(tQ+zD)\exp(\lambda tQ+wD)\one .
\]
The moments are its derivatives in $z,w$ at zero. Since $Q$ is a smooth rational function of $(\pi,F)$ with denominators bounded below, these moments are real analytic near the compact parameter set and $t=0$. The mixed-feature numerators vanish at $t=0$ identically, even off the feasible set in its affine neighborhood, because both exponential factors at $t=0$ are diagonal. The division by $t$ has a removable singularity. Thus $\Phi_t=\Phi_0+R_t$ with $\sup_\vartheta\|D_\vartheta R_t\|\le C t$. Here $\Phi_0$ consists of atomic moments $\sum_i\pi_i d_i^k$ and $C(d)F$.

The atomic moment map is injective for sorted unknown distinct $d$: differences of two measures have at most $2n$ atoms, and the Vandermonde through order $2n-1$ forces all signed weights to vanish. Its Jacobian is injective as well. A null tangent gives
$\sum_i(\dot\pi_i p(d_i)+\pi_i\dot d_i p'(d_i))=0$ for every polynomial $p$ of degree at most $2n-1$. Hermite interpolation makes evaluation of these values and derivatives bijective (a nonzero polynomial with double roots at all $d_i$ has degree at least $2n$), so the tangent is zero. Compactness, the positive mass floor, and uniform Taylor remainder give a uniform linear lower distance bound on close pairs; compact injectivity gives the same on distant pairs. In the calibrated case this follows immediately from linear Vandermonde inversion. Then the uniformly injective $C(d)$ and its Lipschitz dependence recover the distance in $F$: use
\[
 C(d)(F-F')=C(d)F-C(d')F'+(C(d')-C(d))F'.
\]
Consequently $\|\Phi_0(\vartheta)-\Phi_0(\vartheta')\|\ge c\|\vartheta-\vartheta'\|$ for some $c>0$. Integrating the derivative bound on $R_t$ along the segment in the convex bounding set yields
\[
 \|\Phi_t(\vartheta)-\Phi_t(\vartheta')\|\ge(c-Ct)\|\vartheta-\vartheta'\| .
\]
For all small enough $t$ the constant is at least $c/2$.

The observable unbiased estimator of $X^pY^q$ is $(N_1)_p(N_2)_q/[t^p(\lambda t)^q]$. The identity $(N)_p^2=\sum_{r=0}^p\binom pr^2r!(N)_{2p-r}$ and conditional Poisson independence give variance $O(t^{-(p+q)})$ for this normalized monomial. Mixed features use degree at most $2n-2$ and an additional factor $1/t$, making each feature variance $O(t^{-2n})$; the first-bin features satisfy the same bound. A finite-coordinate Chebyshev bound gives empirical vector error $O(\varepsilon)$ with probability $1-\beta$ after $O_\beta(\varepsilon^{-2}t^{-2n})$ independent runs. A nearest feasible exact-moment fit has feature error at most twice the empirical error and hence parameter distance $O(\varepsilon)$. One may use a measurable near-minimizer from a fixed dense sequence. On the positive compact domain $Q$ and $\sigma(Q)$ are Lipschitz functions of the feasible coordinates. Adjusting constants proves the upper bound; no claim about the time cost of global nonlinear fitting is made.

\subsection{A hard perturbation hidden in high polynomial degrees}
Let $V_r$ be the span of evaluation vectors $d^j$, $0\le j\le r$, and let $u,v$ be the normalized orthogonal evaluation vectors of degrees $n-1,n-2$. Every coordinate of $u$ is nonzero, since the vector with entries $1/\prod_{j\ne i}(d_i-d_j)$ spans the top orthogonal line by the Lagrange leading-coefficient identity. Put $H=uu^T$ and $S=uv^T-vu^T$. For $c_0\in(a,b)$ and sufficiently small fixed $\delta>0$ and $\eta$ near zero,
\[
 Q_\eta=c_0(\one\one^T-nI)+\delta S+\eta H
\]
has strictly positive rates within the bounds and uniform stationary distribution. The EPR as a function of $\eta$ is strictly convex: each pair contributes $(2y/n)\log((x+y)/(x-y))$ with $x=c_0+\eta H_{ij}$ and $y=\delta S_{ij}$, and its second derivative is
$8xy^2H_{ij}^2/[n(x^2-y^2)^2]$. At least one term is positive. Choose an interior $\eta_*$ where the derivative does not vanish; then $|\sigma(Q_{\eta_*+z})-\sigma(Q_{\eta_*})|\ge c_1|z|$ for sufficiently small $z$.

To compare normalized mixed intensity moments, expand time-ordered correlation functions
\[
 n^{-1}\one^TD e^{s_1Q}D\cdots e^{s_{k-1}Q}D\one
\]
in their convergent generator series, and telescope each word in the two models $Q_{\eta_*},Q_{\eta_*+z}$. Every difference word contains a marked $zH$. From each endpoint the base, skew and symmetric generators preserve $V_r$ for $r\le n-3$; fewer than $n-2$ occurrences of $D$ on either side therefore force zero. If exactly $n-2$ occur on a side, at least one additional generator factor is needed there, since $H$ kills $D^{n-2}\one$. With $K=2n-2$, the normalized moments of total degree $k$ hence differ by
\[
 \begin{array}{c|cccc}
 k&k\le K-3&K-2&K-1&K\\\hline
 \text{difference}&0&O(|z|t^3)&O(|z|t^2)&O(|z|t)
 \end{array}
\]
uniformly in positive adjacent bin lengths $s_1,s_2\le t$, by integrating the absolutely convergent word estimates over the normalized domains. This reasoning also holds for transposed factors from the left boundary.

For higher-degree estimates, couple the two hidden paths using the same uniformization Poisson clock (rate at least $(n-1)b$) and common start. The probability of disagreement per clock event is $O(|z|)$ by rowwise maximal coupling, so the variation norm of the signed normalized-intensity difference is $O(|z|t)$.

For observed counts $(p,q)$, $j=p+q$, their probability difference is the integral of
\[
 e^{-s_1X-s_2Y}\frac{(s_1X)^p(s_2Y)^q}{p!q!}
\]
against that signed measure. Reference probability is at least $e^{-2Mt}(ms_1)^p(ms_2)^q/(p!q!)$. For $j\ge K$, the variation estimate bounds the sum of squared differences divided by reference probabilities by
$O(z^2t^2)\sum_{j\ge K}(2M^2t/m)^j/j! = O(z^2t^{K+2})$.
For $j<K$, expand the exponential through term $K-1-j$; the moment table bounds the probability difference by $O(|z|s_1^ps_2^q t^{K+1-j})$, including the remainder by the variation estimate. Their finite chi-square sum is $O(z^2 t^{K+3})$. In total,
\[
 \chi^2(P_{\eta_*+z}\,\|\,P_{\eta_*})\le C z^2t^{2n}.
\]
This bound holds for any two allowed durations, even much shorter than $t$. With adaptive fresh runs, conditional likelihood-ratio second moments iterate; after $M_0$ runs their product is bounded by $(1+Cz^2t^{2n})^{M_0}$. Total variation is at most half the square root of this bound minus one. Taking $z$ proportional to the target error so the two entropy productions differ by more than $2\varepsilon$, two-point testing requires $M_0\ge c_\beta\varepsilon^{-2}t^{-2n}$. This proves the matching lower. For a deterministic cumulative exposure cap $T$, apply the same per-run bound with $t$ replaced by $\max(s_1,s_2)$: it is at most $Cz^2t^{2n-1}(s_1+s_2)$. The squared likelihood ratio times the negative exponential of $Cz^2t^{2n-1}$ times cumulative exposure is a supermartingale. Under the cap its second moment is bounded by $e^{Cz^2t^{2n-1}T}$, including finite stopping by truncation and Fatou. Testing gives $T=\Omega(\varepsilon^{-2}t^{-(2n-1)})$, attained in order by the fixed schedule. This proves Theorem~\ref{thm:rate}.

This theorem deliberately charges independent stationary restarts and two bins, not an uninterrupted record, and requires strictly positive rates and a positive well-separated calibration. It does not bound the problem with full arrival times or arbitrarily many bins per run. Nor does it extend a finite EPR error guarantee to sparse one-way boundaries. When only the available number of hidden states is unknown, the exact identification theorem and the finite exact cutoff still apply, but no dimension-uniform statistical rate follows.

\section{Scope and comparison}
Weighted occupation times, their atoms and distributional computation are classical \cite{Sericola}. The directed-rate formula in Lemma~\ref{lem:jump} concerns the discontinuity of the density, not merely the atoms of the distribution. Ryd\'en's work \cite{Ryden} addresses identifiability and order of complete continuous-time observed processes; the estimation literature \cite{Recursive,Seasonal} uses both event-time and binned observations. Recent full labeled occupation-time recovery \cite{Pemmasani} uses the entire vector of occupations and studies residual equivalences. The present statements concern one scalar reporter, a single ordered two-window joint marginal, arbitrary unknown distinct calibration and sparse irreducible generators. Our contribution is the exact reconstruction in this restricted experiment and its quantitative finite-window consequences, not a claim that MMPP identification or Markov reward inversion as such is new. The derivation uses established tools. Global priority is not established by our focused literature comparison.

The two windows are measured with known durations and a common calibrated time unit. If the latter is unknown, simultaneous rescaling of $Q,d$ and the time units cannot be resolved. The model excludes hidden resets at the boundary, reporter-dependent state transitions and detector dead time. It does not describe all physical dissipation mechanisms. In particular a mathematically identified path-entropy-production rate cannot be equated with heat without specifying thermodynamic structure.

\paragraph{Verification and provenance.}
This manuscript is primarily AI-generated mathematical research. The homogeneous full-count inverse, stationary-switch full-count inverse, and downstream full-count inverse without stationarity have actual Lean~4.36.0 proofs using the literal canonical Poisson uniformization above, joint reward/end-state measures, conditional count masses, actual density decomposition and directed endpoint jumps. The exact homogeneous theorem permits arbitrary finite row generators (not necessarily irreducible) and positive initial masses, with normalized starts as its probability-law specialization. The two-window finite ordinary-count probability cutoff $M_2(N)$ is formalized for $\mathrm{Fin}$-indexed hidden state spaces of size at most $N$, with known positive durations shared by compared models. Its proof includes the actual affine matrix-exponential representation, cleared polynomial minors, local root charts, rank transport, uniform determinant replacement and explicit degree bound; no analytic-order oracle is assumed. The corresponding microscopic inverse uses the full-count theorem. The general $b$-factor analytic lemma, finite factorial-moment variant, stationary entropy-production corollaries, negative examples and short-window statistical minimax theorem remain written mathematical proofs outside the protected Lean statement list. Exact donor sources passed independent strict kernel replay with only standard axioms. The repaired standalone seven-target package passed the protected Comparator and its paranoid mode on the exact frozen source, including the default and paranoid Lean kernels, lean4lean, nanoda, con-leche and con-ron; a sandbox-refusal negative control failed as expected. The proof source is pinned at \href{https://github.com/jjtripodo-lgtm/oracle-ordered-counts-lean/tree/7bf9b02be50bbac993e99536feaf3207fd12e96a}{commit 7bf9b02be50b} (Apache-2.0); only registry metadata changed after the protected run. This is local mechanical verification of the seven named statements, not venue registration or human personal review. John Tripodo is the sole human contributor and research director; none of the contribution has been personally checked and understood by a human. No empirical validation is claimed. All worked counterexample data are contained in the text.

\appendix
\section{A finite exact comparison criterion}
\label{app:finite-comparison}

We prove the finite exact-data consequence stated above. The hidden state count is bounded by a known finite upper bound. The list need not be estimated by high
factorial moments; the same cutoff applies to ordinary count
probabilities. These statements do not furnish a dimension-uniform
condition number, nor an optimal finite-sample estimator.

\subsection{A zero-multiplicity bound for matrix exponential products}

Consider a product of $b$ matrix exponentials with affine dependence on
a real scalar $u$,
\[
G(u)=\mu\prod_{\ell=1}^b
  \exp\{t_\ell(B_\ell-uD_\ell)\}\,\mathbf{1}.
\]
Here $B_\ell$ are real matrices of common order at most $N$,
$D_\ell$ are real diagonal matrices with distinct entries in each
factor, $t_\ell>0$, and $\mu$ is a fixed real row vector. No stochastic
hypothesis is needed in this subsection. A second such expression
$\widetilde G$ may have a different order, matrices, and row vector.
The times need not agree for the lemma.
Both expressions are entire functions of $u$.

\medskip\noindent
\textbf{Lemma (uniform zero multiplicity).}
Put
\[
R=2N^b,\qquad h=b(N-1),\qquad
M_b(N)=R-1+R(2R-1)h .
\]
Either $G-\widetilde G$ is identically zero, or its zero at any specified
finite real point has order at most $M_b(N)$.

\medskip\noindent
\textit{Proof.}
Translate the specified real point to zero (this merely alters the real $B_\ell$).
For large real $u$, the roots of
\[
P_\ell(z,u)=\det(zI-B_\ell+uD_\ell)
\]
are distinct and real: scaling by $1/u$ gives a simple real diagonal
limit, and real simple roots remain real locally. Each $P_\ell$
has total degree at most its order, is monic in $z$, and its roots
are algebraic functions of $u$, bounded near every finite point and
$O(1+|u|)$ at infinity. The same holds for the second model.

On a domain where the root branches are defined, expand each matrix
exponential by its simple spectral projections. The difference
$f=G-\widetilde G$ is a constant linear combination of at most
$R$ functions of the form
\[
f_i(u)=\frac{A_i(u)}{L_i(u)}e^{E_i(u)}, \qquad
L_i(u)=\prod_{\ell=1}^b P_{\ell,z}(\lambda_{i,\ell},u),\qquad
E_i(u)=\sum_{\ell=1}^b t_\ell\lambda_{i,\ell}(u).
\]
Here $A_i$ is the product of adjugate matrices contracted with the
endpoint vectors. As polynomials in $u$ and the selected roots,
$A_i$ and $L_i$ have total degree at most $h$.
Moreover
\[
L_i\lambda_{i,\ell}'=
-\frac{L_i}{P_{\ell,z}(\lambda_{i,\ell},u)}
  P_{\ell,u}(\lambda_{i,\ell},u)
\]
is a polynomial of degree at most $h$, by differentiating
$P_\ell(\lambda_{i,\ell},u)=0$. In particular $L_i E_i'$ has that
degree bound. All degree statements concern these explicit
polynomial representatives before evaluating them on the roots.

Write $f_i^{(k)}=b_{i,k} e^{E_i}$. Induction shows
\[
 b_{i,k}=\frac{C_{i,k}}{L_i^{\,2k+1}},
 \qquad \deg C_{i,k}\le (2k+1)h.                         \tag{A.1}
\]
For $k=0$ this is the amplitude formula. If $C=C_{i,k}$,
$L=L_i$, and $m=2k+1$, the numerator for the next derivative is
\[
 L^2 C'-m LL'C+L^2 E_i'C .
\]
Differentiating a representing polynomial and multiplying by $L$
increases its degree by at most $h-1$. Thus the first two displayed
terms have degree at most $\deg C+2h-1$; the last at most
$\deg C+2h$, proving (A.1).
The case $h=0$ (order-one matrices only) is the ordinary
constant-exponential case and follows directly as well.

Assume $f$ is not identically zero. Let $r\le R$ be the dimension over
$\mathbb C$ of the span of these branch functions, as analytic germs.
For every $r$-element subset $I$ of the indexed list, write $W_I$
for its Wronskian. It is zero for a dependent subset and nonzero
for an independent subset (the analytic Wronskian criterion).
Remove the column exponentials and clear their denominators:
\[
C_I=
 \left(\prod_{i\in I}L_i^{\,2r-1}\right)
 e^{-\sum_{i\in I}E_i} W_I .
\]
By (A.1) every entry of the resulting determinant is polynomial
in $u$ and the roots of degree at most $(2r-1)h$. Consequently
$C_I$ has a polynomial representative of degree at most
\[
B=r(2r-1)h .
\]

The central simplification is to combine \emph{all} maximal
Wronskian minors rather than take a field norm:
\[
 T(u)=\sum_{|I|=r} C_I(u)^2 .                           \tag{A.2}
\]
The Galois group of a common splitting field permutes the indexed
terms (and hence the minors up to signs). Differentiation extends
uniquely to this characteristic-zero algebraic extension and commutes
with these permutations. Thus (A.2) belongs to $\mathbb C(u)$.
It is also integral over $\mathbb C[u]$, since all the eigenroots
are integral over that ring and every $C_I$ is represented by a
polynomial. As $\mathbb C[u]$ is integrally closed, $T$ is a polynomial.
Its growth at infinity bounds its degree by $2B$.
It is not identically zero: at a sufficiently large real $u$ all
eigenroots and all $C_I$ are real; at least one minor is not
identically zero, so the sum of squares is positive at some such
point. We use squares, not absolute values, in (A.2).

Now suppose the entire difference $f$ vanishes at zero to order $m$.
We may assume $m\ge r-1$. For any nonzero $W_I$, its columns form
a basis of the full space, so one column can be replaced by $f$
to change the Wronskian by a nonzero constant. Multiply column $i$
of this modified determinant by $L_i^{2r-1}$, exactly as before.
All unreplaced entries, after removing the corresponding exponentials,
are bounded near zero by (A.1). Entries in the replaced column,
which are derivatives of $f$ of order $k\le r-1$ multiplied by a
bounded algebraic factor, are $O(|u|^{m-k})$. The exponential factors
and their reciprocals are bounded as well, since all roots remain
finite. We may work on any small slit sector avoiding other
discriminant zeros; no simple-root hypothesis is made at zero itself.
It follows that every $C_I$ is $O(|u|^{m-r+1})$ there, including the
identically zero minors. Equation (A.2), which is an ordinary polynomial,
has zero order at least $2(m-r+1)$. Therefore
\[
 2(m-r+1)\le \deg T\le 2B ,
 \qquad m\le r-1+B\le M_b(N).
\]
This proves the lemma. \(\square\)

\subsection{Application to exact count probabilities and moments}

For a finite-state noninvasive Poisson reporter, the joint pgf of
counts in $b$ ordered bins has the form
\[
 \mathbb E \prod_{\ell=1}^b z_\ell^{N_\ell}
   =\alpha\prod_{\ell=1}^b
       \exp\{t_\ell(Q_\ell+(z_\ell-1)D_\ell)\}\mathbf 1 .
\]
The same formula includes $b=1$ with several simultaneously recorded
conditionally independent reporters, replacing the diagonal tilt by
their linear combination. All transforms are entire: each conditional
Poisson mean is bounded for the model in question. 

For two candidate models of order at most $N$, choose any affine
line through a fixed real transform base point. On a dense open
set of directions all leading diagonal field values in each bin
and model are distinct, provided the individual
signature vectors are distinct (for scalar ordered bins this just
requires each direction coordinate nonzero). The lemma applies to
each such line, including when the shifted matrices are no longer
generators. If all partial derivatives of the difference through
total order $M_b(N)$ vanish at that base point, every one of
these line restrictions is identically zero; hence the entire
multivariate transform is identical by density and continuity.

At the pgf base point $\mathbf 0$ these derivatives are exactly
factorial multiples of the count probabilities. At $\mathbf 1$
they are the mixed falling-factorial moments. Thus either of the
following finite lists, in its entirety, determines the exact law
within the dimension-bounded model:

\[
\begin{array}{ll}
\text{ordinary count probabilities:}
 &\Pr(N_1=k_1,\ldots,N_b=k_b),\quad \sum k_i\le M_b(N),\\
\text{mixed factorial moments:}
 &\mathbb E\prod_i(N_i)_{k_i},\quad \sum k_i\le M_b(N).
\end{array}
\]
These lists are alternatives, not additional required measurements.
The dimension bound concerns the hidden model, not the number of
counts in a run.

With one scalar reporter in two ordered adjacent bins the cutoff is
\[
 M_2(N)=2N^2-1+4N^2(4N^2-1)(N-1).
\]
Combined with the ordered-bin identification theorem, this determines
the unknown state order (at most $N$), unknown distinct intensities,
and the full microscopic directed generator up to permutation.
An unknown full-support start is allowed in the homogeneous
experiment. With an unknown switch of both rates and calibration,
recovery of both generators uses a stationary first-bin start;
without that assumption only the downstream generator and calibration
alignment are guaranteed by the existing inverse theorem.
The cutoff itself applies to any starts, but does not grant a
stronger microscopic inverse than those established identifiability
hypotheses.

For example, $N=3$ gives the two-bin cutoff $2537$. These are conservative upper bounds,
not optimal orders. The point is polynomial finite determinacy,
not the large numerical constants.

\subsection{Why exact finite determinacy is not a uniform sample bound}

A dimension restriction cannot simply be removed. In the
highest-discrete-polynomial perturbation used in the short-window
lower bound, two positive generators of order $n$ have different
entropy production but all mixed factorial moments of total degree
at most $2n-5$ agree for \emph{every} pair of bin lengths.
Given any prescribed finite moment order, choosing $n$ larger
provides such a counterexample. This is a moment-list necessity
result, not an assertion about arbitrary functions of the count law
or a finite ordinary-probability list without a dimension bound.

On a compact, identifiable, dimension-bounded parameter set the
finite probability map nevertheless gives uniform fixed-accuracy
consistency. For instance fix the bin durations, allow any
$n\le N$ with sorted, bounded, uniformly separated intensities,
and impose positive upper and lower bounds on all off-diagonal
rates on the nontrivial state spaces. Start stationarily.
The finite union of these parameter sets, with permutation removed
by sorting and dimension treated discretely, is compact. The ordered
two-bin inverse theorem and the finite cutoff show that the finite
probability vector $p(\theta)$ is continuous and injective there.
For any fixed parameter tolerance $\varepsilon>0$ the modulus
\[
 \eta(\varepsilon)=
 \min_{\operatorname{dist}(\theta,\theta')\ge\varepsilon}
   \|p(\theta)-p(\theta')\|_\infty
\]
is strictly positive when that set of separated pairs is nonempty.
Estimating each retained probability by its empirical frequency
from independent fresh runs, a nearest feasible-vector fit has
parameter error below $\varepsilon$ whenever the maximum frequency
error is less than $\eta(\varepsilon)/3$. A union of Hoeffding
bounds gives a sample count of order
$\eta(\varepsilon)^{-2}\log(D/\delta)$, where $D$ is the number of
retained coefficients and $\delta$ the demanded failure probability.
This is a compactness-based consistency statement, not an explicit
bound on $\eta$. Entropy production is continuous in this strictly
positive compact class. In a sparse-support class one-way edges can
instead give infinite entropy production, and this argument must
not be used to claim uniform finite numerical error across that
singular boundary.

Theorem~\ref{thm:rate} is stronger in its own resource model: for fixed state count $n\ge3$, compact positive rates and separated positive intensities, a single appropriate ordered duration ratio gives matching independent-run sample complexity $\Theta(\varepsilon^{-2}t^{-2n})$ for small target error $\varepsilon$. That theorem uses a low-order first-jump estimator and
matching perturbative information bound, not the very conservative
finite exact cutoff proved here. In particular it concerns short
windows and independent fresh stationary runs, not arbitrary
continuous timestamps or unknown state order without a ceiling.

\end{document}